\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\GF}{\operatorname{GF}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Rad}{R}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Affine orbits of quadratic functions and 3-designs: a conjecture of Liu and Ding}
\hypersetup{pdftitle={Affine orbits of quadratic functions and 3-designs: a conjecture of Liu and Ding},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
Let $q = 2^m$ with $m \ge 3$. Liu and Ding conjectured that the images of $\{u \in \GF(q) : \Tr(u^3-u) = 1\}$ under the affine maps $x \mapsto ax+b$, $a \ne 0$, form a $3$-design if $m \not\equiv 0 \pmod 4$. We prove this conjecture and show that the condition on $m$ is also necessary. The result is a special case of a criterion for the support of an arbitrary quadratic function $f$ on $\GF(q)$, $q \ge 16$: its affine orbit is a $3$-design if and only if $f$ does not vanish on the radical of its polar form, or the radical has exactly two elements and a certain character sum is equal to $-1$ for all values of its parameter. We also determine all $c \in \GF(q)$ for which the Gold function $\Tr(u^{2^h+1}+cu)$ with $\gcd(h,m)=1$ gives a $3$-design. All theorems are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $q$ be a prime power. The group $\mathrm{GA}_1(q)$ of the maps $x \mapsto ax+b$ with $a \in \GF(q)^*$ and $b \in \GF(q)$ is $2$-transitive on $\GF(q)$. Hence the orbit
\[
\mathcal{O}(B) = \{aB+b : a \in \GF(q)^*,\ b \in \GF(q)\}
\]
of a base block $B \subseteq \GF(q)$ with $|B| \ge 2$ is a $2$-design. It is a $3$-design only for special blocks. Recall that a set of $k$-subsets of a $v$-set is a $t$-$(v,k,\lambda)$ design if every $t$-subset lies in exactly $\lambda$ of them. We always require $k \ge t$ and $\lambda > 0$.

Liu and Ding~\cite{ld} studied several base blocks that are given by trace functions. One of them is
\[
B_2 = \{u \in \GF(q) : \Tr(u^3-u) = 1\}, \qquad q = 2^m,\ m \ge 3,
\]
where $\Tr$ is the absolute trace. They determined the size and the stabiliser of $B_2$ and therefore the parameters of the $2$-design $\mathcal{O}(B_2)$. They confirmed the following statement by computer for $m \in \{3,5,6,7\}$ and stated it as a conjecture~\cite[Conjecture~1]{ld}: if $m \not\equiv 0 \pmod 4$, then $\mathcal{O}(B_2)$ is a $3$-design. We prove it in the following sharp form.

\begin{theorem}\label{thm:ld}
Let $q = 2^m$ with $m \ge 3$. Then $\mathcal{O}(B_2)$ is a $3$-design if and only if $m \not\equiv 0 \pmod 4$.
\end{theorem}

If $m \not\equiv 0 \pmod 4$, then by~\cite[Theorem~21]{ld} $\mathcal{O}(B_2)$ is a $2$-$(q,k,k(k-1)/2)$ design, where $k = 2^{m-1}$ for even $m$ and $k = 2^{m-1}-\left(\frac{2}{m}\right)2^{(m-1)/2}$ for odd $m$, with the Jacobi symbol $\left(\frac{2}{m}\right)$. Together with Theorem~\ref{thm:ld}, this gives a $3$-design with the parameters
\[
3\text{-}\Bigl(2^m,\ k,\ \frac{k(k-1)(k-2)}{2(2^m-2)}\Bigr).
\]
For $m = 3, 5, 6, 7$ the last parameter is $10$, $114$, $240$, and $660$.

Theorem~\ref{thm:ld} follows from a criterion for all quadratic functions. Let $F = \GF(q)$ with $q = 2^m$. A function $f : F \to \F_2$ is \emph{quadratic} if $f(0) = 0$ and its polar form $\beta(x,y) = f(x+y)+f(x)+f(y)$ is biadditive. Its \emph{radical} is $\Rad = \{r \in F : \beta(r,y) = 0 \text{ for all } y \in F\}$, and its \emph{support} is $\{x \in F: f(x) = 1\}$. For $\lambda \in F$ let
\[
S(\lambda) = \sum_{\alpha \in F^*} (-1)^{\beta(\alpha,\lambda\alpha)}.
\]

\begin{theorem}\label{thm:crit}
Let $q = 2^m \ge 16$, let $f$ be a quadratic function on $F = \GF(q)$, and let $B$ be its support. Then $\mathcal{O}(B)$ is a $3$-design if and only if one of the following holds:
\begin{enumerate}
\item[(i)] $f(r) = 1$ for some $r \in \Rad$;
\item[(ii)] $|\Rad| = 2$ and $S(\lambda) = -1$ for all $\lambda \in F \setminus \{0,1\}$.
\end{enumerate}
\end{theorem}

Condition~(i) means that $f$ takes the values $0$ and $1$ equally often (see Lemma~\ref{lem:tau}). The rank of an alternating form is even, so $|\Rad| = 2^{m-2j}$ for some $j \ge 0$. For even $m$, condition~(ii) is therefore impossible, and we obtain a simple statement: \emph{for even $m \ge 4$, the affine orbit of the support of a quadratic function $f$ is a $3$-design if and only if $f$ is balanced.} In particular, a quadratic bent function never gives a $3$-design in this way.

A \emph{Gold function} is a function $f_{h,c}(u) = \Tr(u^{2^h+1}+cu)$ with $c \in F$ and $\gcd(h,m) = 1$. For these functions the criterion can be evaluated completely.

\begin{theorem}\label{thm:gold}
Let $q = 2^m$ with $m \ge 4$, let $\gcd(h,m) = 1$, and let $c \in \GF(q)$. The affine orbit of $\{u \in \GF(q) : \Tr(u^{2^h+1}+cu) = 1\}$ is a $3$-design if and only if $m$ is odd or there is an $r \in \GF(q)$ with $r^4 = r$ and $\Tr(cr) = 1$.
\end{theorem}

For even $m$, the last condition means that the trace of $c$ from $\GF(q)$ to $\GF(4)$ is not zero. It therefore holds for exactly $3q/4$ of the elements $c$.

\paragraph{Related work.}
Tang~\cite{ta} gave a general characterization of the base blocks whose affine orbit is a $3$-design, in terms of a sum over pairs of field elements~\cite[Theorem~9]{ta}. Tang used it to construct $3$-designs from APN functions, in particular from blocks that are defined by the values of $(x+1)^s+x^s$ for Kasami and Gold exponents~$s$~\cite[Theorems~13 and~16]{ta}. Our proof counts in the same way. What is new is the evaluation for quadratic functions, which gives a short criterion and also a proof of the negative cases. For odd $m$ and $\Tr(c) = 0$, a translation $u \mapsto u+b$ transforms $f_{h,c}$ into $f_{h,0}$ or $f_{h,0}+1$. Complements of the blocks of a $3$-design form a $3$-design again if they have at least three elements, so in this case only the function $\Tr(u^{2^h+1})$ has to be considered, and \cite[Theorem~10]{ta} applies to it with $t = 2^h+1$ and $d = 1$. The block $B_2$ with odd $m$ has $c = 1$ and $\Tr(c) = 1$ and is not of this form. Families of $2$-designs from quadratic functions and from the Gold function are constructed in~\cite{xl,xcl}.

\section{Counting affine maps}
Let $F = \GF(q)$ with $q = 2^m$, let $f$ be a quadratic function on $F$ with polar form $\beta$, radical $\Rad$, and support $B$. We write $\chi(z) = (-1)^z$ for $z \in \F_2$ and
\[
\tau = \sum_{x \in F} \chi(f(x)), \qquad C(\delta) = \sum_{y \in F} \chi(f(y))\,\chi(f(y+\delta)), \qquad P = \sum_{\alpha \in F^*} C(\alpha).
\]
Then $2|B| = q-\tau$. The form $\beta$ is symmetric, and $\beta(x,x) = f(0)+2f(x) = 0$. If $r \notin \Rad$, then $\sum_y \chi(\beta(r,y)) = 0$, because $y \mapsto \beta(r,y)$ is additive and not zero. If $r \in \Rad$, this sum is $q$.

For a $3$-subset $T$ of $F$ let $M(T)$ be the number of pairs $(a,b) \in F^* \times F$ with $T \subseteq aB+b$. Every block of $\mathcal{O}(B)$ is equal to $aB+b$ for the same number $s$ of pairs $(a,b)$, namely the order of the stabiliser of~$B$. Therefore $T$ lies in $M(T)/s$ blocks.

\begin{lemma}\label{lem:count}
Let $T = \{t_1,t_2,t_3\}$ be a $3$-subset of $F$ and let $\lambda = (t_3-t_1)/(t_2-t_1)$, so that $\lambda \in F\setminus\{0,1\}$. Then
\[
8M(T) = (q-1)(q-3\tau)+3P-\tau S(\lambda).
\]
\end{lemma}
\begin{proof}
We have $t \in aB+b$ if and only if $f((t-b)/a) = 1$, and the indicator function of this condition is $\frac12\bigl(1-\chi(f((t-b)/a))\bigr)$. For fixed $a$ we substitute $y = (t_1-b)/a$, and then we put $\alpha = (t_2-t_1)/a$. This gives
\[
8M(T) = \sum_{\alpha \in F^*}\sum_{y \in F} \bigl(1-\chi(f(y))\bigr)\bigl(1-\chi(f(y+\alpha))\bigr)\bigl(1-\chi(f(y+\lambda\alpha))\bigr).
\]
We expand the product and sum over $y$. The constant term gives $q$, the three linear terms give $-3\tau$, and the three quadratic terms give $C(\alpha)+C(\lambda\alpha)+C((\lambda+1)\alpha)$. For the cubic term, biadditivity of $\beta$ gives
\[
f(y)+f(y+\alpha)+f(y+\lambda\alpha) = f(y+\alpha+\lambda\alpha)+\beta(\alpha,\lambda\alpha),
\]
and hence it contributes $-\tau\chi(\beta(\alpha,\lambda\alpha))$. Now we sum over $\alpha \in F^*$. Since $\lambda$ and $\lambda+1$ are not zero, each of the three sums of values of $C$ is equal to $P$.
\end{proof}

If $\lambda \in F \setminus \{0,1\}$, then the triple $\{0,1,\lambda\}$ has the ratio $\lambda$. Hence all triples lie in the same number of blocks if and only if
\begin{equation}\label{eq:const}
\tau S(\lambda) \text{ does not depend on } \lambda \in F\setminus\{0,1\}.
\end{equation}

\begin{lemma}\label{lem:tau}
If $f(r) = 1$ for some $r \in \Rad$, then $\tau = 0$. Otherwise $\tau^2 = q|\Rad|$.
\end{lemma}
\begin{proof}
In the first case $f(x+r) = f(x)+1$ for all $x$, so the substitution $x \mapsto x+r$ gives $\tau = -\tau$. In general,
\[
\tau^2 = \sum_{\delta \in F} C(\delta) = \sum_{\delta \in F} \chi(f(\delta)) \sum_{y \in F} \chi(\beta(y,\delta)) = q\sum_{r \in \Rad} \chi(f(r)),
\]
and all terms of the last sum are $1$ if $f$ vanishes on $\Rad$.
\end{proof}

\begin{lemma}\label{lem:sum}
We have $\sum_{\lambda \in F} S(\lambda) = q(|\Rad|-1)$ and $S(0) = S(1) = q-1$.
\end{lemma}
\begin{proof}
For fixed $\alpha \ne 0$, the element $\lambda\alpha$ runs through $F$. So $\sum_\lambda \chi(\beta(\alpha,\lambda\alpha))$ is $q$ if $\alpha \in \Rad$ and $0$ otherwise. The values at $0$ and $1$ follow from $\beta(\alpha,0) = \beta(\alpha,\alpha) = 0$.
\end{proof}

\section{Proof of the criterion}
\begin{proof}[Proof of Theorem~\ref{thm:crit}]
Assume~(i). Then $\tau = 0$, so \eqref{eq:const} holds, and $|B| = q/2 \ge 3$. The block $B$ contains a triple, so every triple lies in the same positive number of blocks, and $\mathcal{O}(B)$ is a $3$-design. Assume now that~(ii) holds and (i) does not. Again \eqref{eq:const} holds. Moreover $\tau^2 = 2q$, so $\tau \le \sqrt{2q} \le q-6$ for $q \ge 16$, and $|B| = (q-\tau)/2 \ge 3$. Thus $\mathcal{O}(B)$ is a $3$-design.

Conversely, let $\mathcal{O}(B)$ be a $3$-design and assume that $f$ vanishes on $\Rad$. By Lemma~\ref{lem:tau}, $\tau \neq 0$. By~\eqref{eq:const} there is an integer $K$ with $S(\lambda) = K$ for all $\lambda \in F\setminus\{0,1\}$, and Lemma~\ref{lem:sum} gives $2(q-1)+(q-2)K = q(|\Rad|-1)$. This is the same as
\begin{equation}\label{eq:div}
(q-2)(K-|\Rad|+3) = 2|\Rad|-4.
\end{equation}
The radical is a subgroup of $F$, so $|\Rad|$ divides $q$. If $\Rad = F$, then $f$ would vanish on $F$ and $B$ would be empty. Hence $1 \le |\Rad| \le q/2$, and the right-hand side of~\eqref{eq:div} lies between $-2$ and $q-4$. It is a multiple of $q-2 > 2$, so it is zero. Therefore $|\Rad| = 2$ and $K = |\Rad|-3 = -1$, which is~(ii).
\end{proof}

\section{Gold functions}
Let $f = f_{h,c}$ with $\gcd(h,m) = 1$. We use $\Tr(z^2) = \Tr(z)$ and the fact that for every $a \ne 0$ there is a $y$ with $\Tr(ay) = 1$. The function $f$ is quadratic with
\[
\beta(x,y) = \Tr(x^{2^h}y+xy^{2^h}) = \Tr\bigl((x^{2^{2h}}+x)y^{2^h}\bigr).
\]
Since $y \mapsto y^{2^h}$ is a bijection, the radical consists of the $r$ with $r^{2^{2h}} = r$. All elements of $F$ satisfy $r^{2^m} = r$, so $r \in \Rad$ if and only if $r^{2^d} = r$ with $d = \gcd(2h,m)$. If $m$ is odd, then $d = 1$ and $\Rad = \{0,1\}$. If $m$ is even, then $d = 2$ and $\Rad = \{r : r^4 = r\} = \GF(4)$.

\begin{lemma}\label{lem:odd}
If $m$ is odd, then $S(\lambda) = -1$ for all $\lambda \in F \setminus\{0,1\}$.
\end{lemma}
\begin{proof}
We have $\beta(\alpha,\lambda\alpha) = \Tr(\mu\alpha^{2^h+1})$ with $\mu = \lambda+\lambda^{2^h}$. If $\mu = 0$, then $\lambda^{2^h} = \lambda$, and $\gcd(h,m) = 1$ gives $\lambda^2 = \lambda$, a contradiction. So $\mu \ne 0$. The map $\alpha \mapsto \alpha^{2^h+1}$ is an endomorphism of the group $F^*$. If $\alpha^{2^h+1} = 1$, then $\alpha^{2^h} = \alpha^{-1}$ and $\alpha^{2^{2h}} = \alpha$, so $\alpha \in \Rad\setminus\{0\} = \{1\}$. Hence the map is a bijection of $F^*$, and $S(\lambda) = \sum_{z \in F^*} \chi(\Tr(\mu z)) = -1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gold}]
If $m$ is odd, then condition~(ii) of Theorem~\ref{thm:crit} holds by Lemma~\ref{lem:odd}. Let $m$ be even. Then $|\Rad| = 4$, so only condition~(i) is possible. The number $h$ is odd, so $3$ divides $2^h+1$, and every $r \in \GF(4)^*$ satisfies $r^{2^h+1} = 1$. Since $\Tr(1) = m = 0$ in $\F_2$, we get $f(r) = \Tr(cr)$ for all $r \in \GF(4)$, and (i) is the condition of the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ld}]
In characteristic two $u^3-u = u^3+u$, so $B_2$ is the support of $f_{1,1}$.

Let $m \ge 4$. For odd $m$ the claim follows from Theorem~\ref{thm:gold}. Let $m = 2k$. For $r \in \GF(4)$ we have $\Tr(r) = \sum_{i<2k} r^{2^i} = k(r+r^2)$. If $k$ is even, this is zero for all $r \in \GF(4)$. If $k$ is odd and $\omega \in \GF(4)$ has order three, then $\Tr(\omega) = \omega+\omega^2 = 1$. By Theorem~\ref{thm:gold}, $\mathcal{O}(B_2)$ is a $3$-design if and only if $k$ is odd.

Let $m = 3$. Lemma~\ref{lem:odd} shows that \eqref{eq:const} holds, and we only have to show that $|B_2| \ge 3$. Since $f(0) = f(1) = 0$, Lemma~\ref{lem:tau} gives $\tau^2 = 16$, so $|B_2| = (8-\tau)/2 > 0$. Let $x \in B_2$. Then $x \notin \{0,1\}$. We have $x+1 \in B_2$, because $1 \in \Rad$ and $f(1) = 0$, and $x^2 \in B_2$, because $f(x^2) = f(x)$. These three elements are distinct: $x^2 = x$ would give $x \in \{0,1\}$, and $x^2 = x+1$ would give $x^4 = x^2+1 = x$, so $x \in \Rad = \{0,1\}$.
\end{proof}

\begin{remark}
For odd $m$, condition~(ii) of Theorem~\ref{thm:crit} does not hold for all quadratic functions with $|\Rad| = 2$. Let $m = 5$ and $F = \F_2[x]/(x^5+x^2+1)$, and let $f(u) = \Tr(u^3+xu^5)$. A computation shows that $|\Rad| = 2$, that $f$ vanishes on $\Rad$, and that a triple can be covered by $36$, $44$, or $52$ affine maps. So this orbit is not a $3$-design. We also compared the criterion with direct counting for $4 \le m \le 6$, for the Gold functions with all $c$ and all $h < m$ with $\gcd(h,m)=1$, and for several hundred random quadratic functions, and found no disagreement. The bound $q \ge 16$ in Theorem~\ref{thm:crit} cannot be replaced by $q \ge 8$: for $m = 3$, the Gold functions with $\Tr(c) = 1$ and $c \ne 1$ satisfy condition~(ii), but their supports have only two elements. These computations are not part of the proofs.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright Theorems~\ref{thm:ld}, \ref{thm:crit}, and~\ref{thm:gold} are formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The code is in the files \path{Proofs/LdCore.lean} and \path{Proofs/LdGold.lean} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{0992208be27dab61b7967a2ff5f32daaf25e76d7}. The field \texttt{F} is an arbitrary finite field with an algebra structure over \texttt{ZMod 2}, and the trace is \texttt{Algebra.trace}. The central definitions and the main theorems in the namespace \texttt{LiuDing} are:\par}
{\footnotesize
\begin{verbatim}
def affImage (B : Finset F) (g : Units F x F) : Finset F :=
  B.image fun x => g.1 * x + g.2
def affineOrbit (B : Finset F) : Finset (Finset F) := univ.image (affImage B)
def IsDesign (t k l : N) (BB : Finset (Finset F)) : Prop :=
  (forall B in BB, #B = k) /\
    forall T : Finset F, #T = t -> #{B in BB | T sub B} = l
def IsThreeDesign (BB : Finset (Finset F)) : Prop :=
  exists k l, 3 <= k /\ 0 < l /\ IsDesign 3 k l BB
def liuDingBlock : Finset F := {u | Algebra.trace (ZMod 2) F (u ^ 3 - u) = 1}

theorem liu_ding_iff {m : N} (hq : Fintype.card F = 2 ^ m) (h3 : 3 <= m) :
    IsThreeDesign (affineOrbit (liuDingBlock F)) <-> not (4 | m)

theorem gold_isThreeDesign_iff {m h : N} (hq : Fintype.card F = 2 ^ m)
    (h4 : 4 <= m) (hm : Nat.Coprime h m) (c : F) :
    IsThreeDesign (affineOrbit
      {u | Algebra.trace (ZMod 2) F (u ^ (2 ^ h + 1) + c * u) = 1}) <->
    Odd m \/ exists r : F, r ^ 4 = r /\ Algebra.trace (ZMod 2) F (c * r) = 1

theorem isThreeDesign_iff [CharP F 2] (hq : 16 <= Fintype.card F)
    (hf : IsQuad f) :
    IsThreeDesign (affineOrbit (supp f)) <->
      (exists r in radical f, f r = 1) \/
        (#(radical f) = 2 /\ forall l, l != 0 -> l != 1 -> twist f l = -1)
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols.) The theorem \texttt{liu\_ding\_galoisField} states the conjecture for \texttt{GaloisField 2 m}. The formal proof follows the text above. The check file \path{Proofs/Check/LiuDing.lean} runs \texttt{\#print axioms} on these four theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no custom axiom. The explicit parameters after Theorem~\ref{thm:ld}, the consequences for even $m$ after Theorem~\ref{thm:crit}, and the count $3q/4$ are not formalized.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, and GitHub, with a web search, and in the works that cite~\cite{ld} according to OpenAlex and Semantic Scholar. We found no earlier proof of the conjecture and no earlier formalization. We could not access the full text of~\cite{xcl}; its abstract announces $2$-designs from Gold functions.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google; Version~1 was reviewed with Gemini) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}